\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,enumitem,needspace}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\date{{\large Márton Hraboczki}\\[3pt]December 31, 2026}
\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 9pt
  {\normalsize\@date\par}
  \endgroup\vskip 14pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent \AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ques}[thm]{Question}

\theoremstyle{result}
\newtheorem{main}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\allowdisplaybreaks
\pretocmd{\section}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{defn,lem,thm,prop,cor,ques,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}

\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for
critical review and local corrections.}
\newcommand{\metadata}[2]{%
\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent\textit{MSC 2020.} #1\par
\smallskip\noindent\textit{Keywords.} #2\par
\endgroup}
\newcommand{\frontcontents}{%
\pdfbookmark[1]{Contents}{contents}
\begingroup\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}\tableofcontents\endgroup
\clearpage}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}%
\noindent\emph{#1.}\enspace\ignorespaces}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
pdflang={en}}
\newcommand{\Ch}{\mathrm{Ch}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\tc}{\operatorname{tc}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\Ult}{\operatorname{Ult}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\len}{\operatorname{lh}}
\newcommand{\la}{\lambda}
\newcommand{\succN}[1]{(\la^+)^{#1}}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\hyp}{\mathsf S}
\newcommand{\bound}{\mathsf B}
\newcommand{\cof}{\operatorname{cf}^{V}}
\newcommand{\ran}{\operatorname{ran}}
\hypersetup{pdftitle={Successor cardinals from short sequences and Chang models},
 pdfsubject={Inner models at singular limits of large cardinals},
 pdfkeywords={Chang model, singular cardinal, Magidor forcing, ultrapower, Hartogs number}}
\newcommand{\proofat}[1]{\hyperref[proof:#1]{\normalfont\small\textit{(proof on p.~\pageref*{proof:#1})}}}
\newcommand{\proofstart}[1]{\par\Needspace{5\baselineskip}\phantomsection\label{proof:#1}}
\newcommand{\mainmark}[2]{\par\Needspace{6.5\baselineskip}\pdfbookmark[2]{Theorem #1. #2}{statement.#1}\nopagebreak}
\begin{document}
\title[Short sequences and Chang models]{Successor cardinals from short sequences\\and Chang models}
\maketitle
\markboth{Short sequences and Chang models}{Short sequences and Chang models}

\begin{summarytext}
How much of the successor of a singular cardinal can be recovered
from a single short sequence of ordinals? Suppose $\la$ has countable
cofinality and is a limit of $<\la$-supercompact cardinals.
We show that the supremum of
$(\la^+)^{L[c]}$ over all ordinal sequences $c$ of length below $\la$
is already obtained as a supremum over bounded subsets of $\la$.
Every fixed length gives a strictly smaller bound. The common supremum
is the rank of a tree of finite comparisons. The model generated by
all bounded $\omega_1$-sequences in $\la$ contains a well-order of
$\la$ of exactly this type. Thus even the supremum over individual
sequences falls strictly below the successor in the Chang model
closed under $\omega_1$-sequences. In the other direction, the
successors in all the Chang models for lengths below $\la$ have
supremum strictly below the successor computed by $L(V_\la)$.
We give a second rank calculation for this supremum and separate
the large cardinal hypotheses needed for the two calculations.
\end{summarytext}
\metadata{Primary 03E45. Secondary 03E55, 03E35.}{Chang model, singular cardinal, Hartogs number,
Magidor forcing.}
\frontcontents

\section{One sequence and a set of sequences}

A well-order of $\la$ is a convenient way of measuring the information
available in an inner model. The relation is coded by a subset of $\la$,
and its order type is absolute. If the code can be obtained from an ordinal sequence
of length $\omega$, what can be gained by allowing length $\omega_1$?
There is a second change one can make. Instead of giving the model a
particular sequence, one can require that it contain all sequences of
the prescribed length. These two changes have very different effects.

Work in $\ZFC$. Throughout, $\la$ is an uncountable strong limit cardinal
of cofinality $\omega$. For an inner model $N$ of $\ZF$, let $\succN{N}$
denote the least ordinal which does not inject into $\la$ in $N$.
This convention works without choice. Write
\[
  \theta_c=\succN{L[c]},\qquad
  \rho=\sup\{\theta_d:d\subseteq\beta\text{ for some }\beta<\la\}.
\]
Square brackets denote a predicate on the ordinals, using the graph
for an ordinal sequence. An expression such as $L(A)$ denotes the
constructible hierarchy over $\tc(\{A\})$. This distinction matters
when $A$ is a set of sequences.

For an infinite cardinal $\nu<\la$ put
\[
 A_\nu=\bigcup_{\xi<\la}{}^\nu\xi,\qquad
 W_\nu=L(A_\nu),\qquad
 \delta_\nu=\succN{\Ch_\nu},\qquad
 \sigma=\sup_{\omega\le\nu<\la}\delta_\nu.
\]
Here $\Ch_\nu$ is the least inner model of $\ZF$ closed under external
$\nu$-sequences of its members. Length subscripts in suprema of this
form range over infinite cardinals. In particular $\Ch_\omega$ is the
ordinary Chang model. The set $A_\nu$ belongs to $\Ch_\nu$, by closure
and separation, so $W_\nu\subseteq\Ch_\nu$.

Our common hypothesis $\hyp$ is that $\la$ is a limit of
$<\la$-supercompact cardinals. This means there are cofinally many
$\chi<\la$ which are $\tau$-supercompact for every cardinal
$\chi\le\tau<\la$.

\mainmark{A}{Individual sequences}
\begin{main}[Individual sequences\enspace\proofat{A}]\label{A}
Under $\hyp$,
\[
  \sup_{c\in{}^{<\la}\Ord}\theta_c=\rho,\qquad
  \sup_{c\in{}^\nu\Ord}\theta_c<\rho
  \quad(\nu<\la).
\]
In fact the latter bound holds simultaneously for all lengths below
any one of the indicated $\chi$. Here the values of $c$ need not be
bounded by $\la$.
\end{main}

\mainmark{B}{A strict separation}
\begin{main}[A strict separation\enspace\proofat{B}]\label{B}
If measurables are cofinal in $\la$, then
\[
 \cof(\rho)=\omega,\qquad
 \rho<\succN{W_{\omega_1}}\le\delta_{\omega_1}.
\]
There is a tree defined from $\la$ and $\omega_1$ alone whose rank is
$\rho$. In $W_{\omega_1}$ it yields a well-order of $\la$ of type $\rho$.
\end{main}

\mainmark{C}{A common upper bound}
\begin{main}[A common upper bound\enspace\proofat{C}]\label{C}
Suppose cofinally many uncountable $\kappa<\la$ carry fine
$\kappa$-complete ultrafilters on $\Pow_\kappa(\tau)$ for cofinally
many cardinals $\tau<\la$. Then
\[
 \sigma=\sup_{\omega\le\nu<\la}\succN{W_\nu}
        <\succN{L(V_\la)}\le\la^+,\qquad \cof(\sigma)=\omega .
\]
The suprema defining $\sigma$ are unattained. The hypothesis follows
from $\hyp$.
\end{main}

Under $\hyp$ the three comparisons fit into a single chain
\[
 \rho<\delta_{\omega_1}<\sigma<\succN{L(V_\la)}\le\la^+ .
\]
The strict inequality at $\delta_{\omega_1}$ on the right uses
nonattainment in Theorem~\ref{C}. The assumptions for the individual
steps are worth distinguishing.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\hline
Result & Sufficient hypothesis & Conclusion\\
\hline
A & $\hyp$ & Short sequences give supremum $\rho$\\
B & Cofinal measurables & $\rho<\delta_{\omega_1}$\\
C & Fine ultrafilters as above & $\sigma<\succN{L(V_\la)}$\\
\hline
\end{tabular}
\end{center}
 In particular one may take a well-order in
$W_{\omega_1}$ for which \emph{no} well-order of the same type is
constructible from an individual short sequence, even of much greater
length. On the other hand, $\sigma$ measures what happens when the
closure requirements are imposed separately. A single model closed
under \emph{every} length below $\la$ contains each bounded restriction
of every subset of $\la$, and the countable sequence of restrictions
along cofinal cuts. It computes $\la^+$ correctly.

\subsection{Background and method}

One way to measure how much of the universe an inner model sees
is to ask whether it computes the successor of a singular cardinal
correctly. For a related covering problem involving Chang models over
derived models see Sargsyan~\cite{Sar}. Here even when several models
all compute too small a successor, the relative sizes of their answers
distinguish the information available to them.

Chang \cite{Ch} introduced a constructibility hierarchy using
infinitary logic. For the countable case see also Kennedy, Magidor
and V\"a\"an\"anen \cite[Theorem 2.12]{KMV}.
Mitchell's work on a sharp for this model
\cite[Definition 1.3 and Theorem 1.5]{Mit} concerns indiscernibles
and the strength of the model as a whole. We ask about one cardinal
in a family of models. A related reason to consider this invariant
comes from perfect set questions at singular cardinals. If
$p\subseteq\la$ and $L[p]$ computes $\la^+$ correctly, the first
$L[p]$-code of a well-order of $\la$ of each possible type gives a
family of size $\la^+$. It meets the range of every continuous
$f:{}^\omega\la\to\Pow(\la)$ whose values code well-orders of $\la$
in at most $\la$ points, using discrete factors on the left and the
bounded topology on the right \cite[Lemma 7.1 and Proposition 7.2]{PS}.
Theorem~\ref{A} bounds the types uniformly even
when $p$ ranges over all subsets of $\la$ constructible from short
sequences. This removes that particular obstruction without giving a
perfect set assertion for arbitrary such parameters.

The proofs begin with Theorem~\ref{B}. To bound many well-orders
simultaneously we keep finite supports for their elements, and
test comparisons by moving the supports into $\omega_1$. Every
countable configuration can be moved there at once. This explains
the appearance of $\omega_1$ and also a difficulty with replacing
it by $\omega$.

For Theorem~\ref{A} we move in the opposite direction. Starting with an
arbitrary sequence, we reduce its entries to common fixed points of
certain normal functions. This lets us insert the required points
into a long product of normal measures. Fuchs's characterization of
Magidor genericity \cite[Theorem 4.4]{F} then applies to the selected
positions. The intervening positions make the local part of that
criterion essential.

For Theorem~\ref{C} the object to be captured is a sequence of
bounded restrictions, each already in every finite stage of a system
of ultrapowers. We combine generators within each stage, in the spirit
of the directedness arguments in Hayut \cite[\S3.1, Lemma 39]{Hay}. A tree
forcing chosen for the given sequence then suffices. There is no need
to identify the entire intersection of the finite stages with a
generic extension. A second tree of comparisons makes the final bound
available inside $L(V_\la)$ without choosing any ultrafilters there.

\section{Codes, closure and ranks}\label{basics}

We use the ordinal pairing that orders pairs first by their maximum
and then lexicographically. It restricts to a bijection of $\tau^2$
with $\tau$ for every infinite initial ordinal $\tau$. It is absolute
between transitive models with the same ordinals. Finite lists are
coded by iteration with a length tag. In particular a graph predicate
and its paired ordinal code give the same constructible universe.
All the class suprema in Theorem~\ref{A} range over definable subclasses
of the set of ordinals up to $\la^+$.

If $\la\le\alpha<\succN N$, then $N$ has a well-order of $\la$ of type
$\alpha$, by Cantor--Bernstein. Conversely any such order in $N$
has type below $\succN N$. Its collapse can be computed in $N$,
since well-foundedness in $V$ implies well-foundedness there. Taking
the supremum of these types gives $\succN N$.

\begin{lem}[Ranks without choice]\label{ranks}
Suppose $T\in N$ is a rooted tree of finite histories, well founded
in $V$ under extension. Suppose $T=\bigcup_{\xi<\la}D_\xi$ by a list
in $N$, with $|D_\xi|^V<\la$ for each $\xi$. Then
$\rk T<\succN N$, with an injection of $\rk T+1$ into $\la$ in $N$
uniformly definable from the list and the tree.
\end{lem}
\begin{proof}
Use the recursion
$\rk(t)=\sup\{\rk(u)+1:u\text{ is a child of }t\}$.
The root rank is $\rk T$. This computation is absolute. Every $\alpha\le\rk T$ occurs, since a node of least
rank at least $\alpha$ would otherwise have a child of rank at least
$\alpha$. The image of $D_\xi$ under the rank map has order type below
$\la$, by its external size. Record the least $\xi$ whose image contains
$\alpha$, together with the position of $\alpha$ in this image.
Pairing gives the injection. No nodes have been selected.
\end{proof}

We give details about the hierarchy used below, since the argument
will compare its stages in several different models. Start with
$B_0=\nu+1$, take unions at limits and set
\[
 B_{\alpha+1}=\tc\bigl(\{B_\alpha\}\cup\Def(B_\alpha,\in)
                              \cup{}^\nu B_\alpha\bigr).
\]
Here $\tc(X)$ is the least transitive set including $X$, and $\Def$
uses finite tuples of parameters. The stages are transitive and
increasing. They contain arbitrarily large ordinals, since the set
of ordinals of each stage is definable over it.

\begin{lem}\label{hierarchy}
The union of the stages is $\Ch_\nu$. An inner model of $\ZFC$
closed under external $\nu$-sequences computes every stage correctly.
Moreover $\cof(\delta_\nu)>\nu$.
\end{lem}
\begin{proof}
Every sequence of length $\nu$ in the union has its range in one stage.
For any finite set of formulas closed under subformulas there are
arbitrarily large stages reflecting those formulas from the union.
Indeed the union is a definable class. In $V$ bound the stages of
witnesses to the existential subformulas with parameters in a given
stage, iterate this operation strictly upwards $\omega$ times and take
the union. Formula induction gives reflection. Separation follows by
definability over such a stage. For replacement include the domain and
parameters in it, so all values of the specified function lie there
by reflection. The range is definable over that stage. For power set,
first bound in $V$ the stages of all subsets in the class of the given
set, then collect them by definability. Pairing and union follow by
definability and transitivity, and the remaining axioms are immediate.
Any closed inner model computes the recursion correctly, since set
satisfaction is absolute and it has all the sequences required at each
step. This also proves minimality.

If a list of length at most $\nu$ were cofinal in $\delta_\nu$, choose
in $V$ an injection into $\la$ in $\Ch_\nu$ for each ordinal on the
list. The list of injections belongs to $\Ch_\nu$ by closure and
padding. Using the first applicable injection and its index would
inject $\delta_\nu$ into $\nu\times\la$ there.
\end{proof}

\section{A tree for the bounded predicates}\label{oneTree}

For an ordinal $\gamma$, write $[\gamma]^r$ for its increasing
$r$-tuples, including the empty tuple for $r=0$. Consider a
well-order on terms $(t,a)$, where $t$ is a symbol of finite arity
$r$ and $a\in[\la]^r$. We allow distinct terms to denote the same
element. Suppose the comparison depends only on the two symbols and
on the joint order and equality pattern of their tuples. For example,
the terms with one symbol of arity two, ordered first by their
larger coordinate and then by the smaller, give a well-order of type
$\la$. We shall encounter much longer orders of this form.

\begin{defn}\label{T}
Let $T$ consist of finite histories of pairs $(a,h)$ where
$a\in[\la]^r$ and $h:[\omega_1]^r\to\la$ has bounded range. For
consecutive pairs $(a,h),(b,k)$ require
\[
                   h(u(a))>k(u(b))
\]
for every increasing injection $u$ of their joint support into
$\omega_1$. Here $u$ acts entrywise. The empty history is the root.
For an inner model $N$ write $T^N$ for the tree obtained by requiring
$h\in N$, always using the ordinal $\omega_1^V$. Put $r_N=\rk T^N$.
\end{defn}

\begin{lem}\label{patterns}
The tree $T$ is well founded. Every order on terms as above with
fewer than $\la$ symbols has type at most $\rk T$.
If its symbols and comparison rules are given by a bounded ordinal
predicate $e$, its type is at most $r_{L[e]}<\theta_e$.
\end{lem}
\begin{proof}
A branch would use only countably many support points. Map their union
in increasing order into $\omega_1$. The tests on adjacent pairs would
give an infinite descent of ordinals.

Restrict the terms to supports in $\omega_1$. There are fewer than
$\la$ such terms, so their quotient order has type below $\la$. Let
$h_t(a)$ be the position of $(t,a)$ in this quotient. Every descending
list on $\la$ yields a history by replacing $(t,a)$ with $(a,h_t)$.
All tests hold by invariance of the comparisons. Choose a representative
of each element of the original order in $V$. If its type is $\beta$,
the tree of descending lists in $\beta$ has root rank $\beta$. The
replacement preserves the root and extensions, so induction gives the
bound.

For the last assertion compute the same restricted quotient in $L[e]$,
using the ordinal $\omega_1^V$. The rank functions $h_t$ belong to
$L[e]$. To apply Lemma~\ref{ranks} to $T^{L[e]}$ group histories by a
common strict bound $\xi<\la$ on support entries and function values.
Each group has external size at most $2^{\max(\aleph_1,|\xi|)}<\la$.
The same argument gives $r_N<\succN N$ for any $N$.
\end{proof}

\begin{prop}\label{compression}
In $\ZFC$ one has $\rk T\le\rho$ and $\rk T<\succN{W_{\omega_1}}$.
\end{prop}
\begin{proof}
All the functions in Definition~\ref{T} belong to $W_{\omega_1}$.
For positive arity use a constructible bijection from $\omega_1^V$
onto its increasing tuples of that arity, and for arity zero use the
single value. Hence $T^{W_{\omega_1}}=T$, giving the strict bound.

Let $T_\xi$ restrict all values to $\xi$, for $0<\xi<\la$. The
collection of all functions $[\omega_1]^r\to\xi$ for $r<\omega$ has
hereditary size below $\la$. Code it by a bounded predicate $d$,
using a well-ordered membership diagram with a distinguished point.
Then $L[d]$ computes $T_\xi$ correctly and $\rk T_\xi<\theta_d$.

The point is that the whole rank is the supremum of these ranks.
An increasing union of trees need not have this property. Here the
map $e(\beta)=\omega\cdot(\beta+1)$ on $\omega_1$ leaves room for
any finite number of insertions before, between and after its values.
Fix a first pair $(a_0,h_0)$ and $\xi<\la$ strictly bounding the
values of $h_0$. On its entire cone replace each $h_i$ by
$\bar h_i(v)=h_i(e\circ v)$. The tests are preserved by composition.
For any placement $v$ of $a_i$, the prescribed placement $e\circ v$
extends to the union of all supports up to that step. Applying the
original tests shows that $\bar h_i(v)<\xi$. Thus the replacement
maps this cone into $T_\xi$ and commutes with restriction. Compare
node ranks, add one at the first node, and take the supremum over all
first nodes to get $\rk T=\sup_{\xi<\la}\rk T_\xi$.
\end{proof}

\begin{rem}[Why the test order is uncountable]\label{testorder}
Replacing $\omega_1$ by a countable ordinal $\xi$ in
Definition~\ref{T} makes the tree ill founded. Choose a countably
infinite ordinal $\zeta>\xi$ and enumerate it without repetition.
Let $a_n$ be the first $n$ points written in increasing order.
The auxiliary tree of increasing maps $a_n\to\xi$, with extension
by inclusion of graphs, has no branch, since a branch would embed
$\zeta$ in $\xi$. It is countable. For $v\in[\xi]^n$ let $h_n(v)$
be the rank of the map sending $a_n$ to $v$ in this auxiliary tree.
These functions have bounded range in $\la$, and
$\seq{(a_n,h_n):n<\omega}$ passes every adjacent test. Even a
countable family of countable test orders can be handled in this
way by taking $\zeta$ above their supremum and a rank function
for each order. The conclusion is specific to this rank construction.
\end{rem}

\section{Products of normal measures}\label{normal}

We next prove the reverse inequality for the tree rank. The products
needed here will also let us compare sequences whose entries arise at
different stages of an iteration.

\subsection{Finite supports}

Fix a measurable $\mu$ and a list $\seq{U_\xi:\xi<\tau}$ of normal
measures on $\mu$, allowing repetitions. A representative is a
function $f:\mu^r\to V$ together with a support $a\in[\tau]^r$.
To compare two representatives, pull both functions back to the
union of their supports and use the iterated ultrafilter quantifiers
in increasing order, the earliest on the outside. For instance, for
$\alpha<\beta$ the two-coordinate test for $X$ is
\[
             \{v:\{w:(v,w)\in X\}\in U_\beta\}\in U_\alpha .
\]
Use the resulting equality and membership relations. Denote the map
on constants for the first $\xi$ positions by $i_\xi:V\to Q_\xi$,
with transitive targets, and set $\gamma_\xi=i_\xi(\mu)$.

\begin{lem}\label{product}
The maps are elementary. Keeping old representatives gives elementary
factor maps. At step $\xi$ the factor is the internal ultrapower by
$i_\xi(U_\xi)$, and the coordinate projection represents $\gamma_\xi$
at every subsequent stage. The sequence of $\gamma_\xi$ is strictly
increasing and continuous. If $\mu<\la$ and $\tau\ge\la$, then
$\gamma_\la=\la$. Every increasing injection of lists matching their
measures induces an elementary map of the targets commuting with the
embeddings of $V$.
\end{lem}
\begin{proof}
Inserting dummy variables leaves all tests unchanged. The ultrapower
theorem follows by induction on formulas, using pointwise choice of
witnesses on a common support at the existential step. Membership is
set-like, since representatives of predecessors can be chosen with
values in the union of the old function's range together with a
default. For well-foundedness take any countable list of true
finite-support tests. Choose values at the countable union of their
positions in increasing order. At each position require that every
test involving it remain true on its unassigned variables. This means
meeting countably many sets in the measure there. Each test is
settled after its last variable. A descending membership chain would
therefore give an actual descent in $V$. These arguments justify the
transitive collapses. Relabelling preserves the formula tests exactly.

A function in $Q_\xi$ on $\gamma_\xi$ has a representative $g$ whose
values are functions on $\mu$, after modification off a large set.
Send its internal ultrapower class to the class represented by
$(u,v)\mapsto g(u)(v)$ with the new variable last. The order of
quantifiers proves that this is an isomorphism, surjective by currying.
Normality identifies the identity function with the old critical
point.

More generally, a factor out of stage $\xi$ fixes every ordinal below
$\gamma_\xi$. For a representative taking values below $\mu$ on the
old support, any predecessor in a longer product is almost constant
in the new variables at each good old input, by $\mu$-completeness.
The constants give an old representative. Thus no new predecessors
appear below the image of the old initial segment, proving the
assertion by induction. At a limit every representative has bounded
support, giving continuity. For $\xi<\la$, the number of supports
and functions into $\mu$ together gives
$|\gamma_\xi|\le\max(|\xi|,2^\mu)<\la$. Strict increase and continuity
now give $\gamma_\la=\la$.
\end{proof}

For each measurable $\mu<\la$, enumerate all its normal measures
without repetition by $\mathcal U_\mu$ of length $\Delta_\mu<\la$.
Use $\xi$ repetitions of this entire list in succession, labelled by
$(\zeta,j)$ for $\zeta<\xi$ and $j<\Delta_\mu$ in lexicographic order.
Call the resulting map $k_{\mu,\xi}$ and put
\[
 h_\mu(\xi)=k_{\mu,\xi}(\mu)\quad(\xi\le\la),\qquad
 b_\mu=k_{\mu,\la}(\mu^+).
\]
Since $\Delta_\mu\cdot\la=\la$, the function $h_\mu$ is normal with
$h_\mu(\la)=\la$. A list of length $\xi$ embeds by selecting one
entry per repetition. Lemma~\ref{product} therefore gives
\begin{equation}\label{sandwich}
 \xi\le i_\xi(\mu)\le h_\mu(\xi),\qquad i_\la(\mu^+)\le b_\mu
\end{equation}
whenever the indicated products are defined.

\begin{prop}\label{bmu}
Suppose measurables are cofinal in $\la$. For each inaccessible
$\chi<\la$ there is $d_\chi\subseteq\chi$ such that
\[
 \sup_{\mu<\chi\ {\rm measurable}} b_\mu\le\theta_{d_\chi}<\rho .
\]
Moreover $\rho=\sup_{\mu<\la\ {\rm measurable}}b_\mu=\rk T$, and
no bounded predicate attains $\rho$.
\end{prop}
\begin{proof}
If $d\subseteq\beta<\mu$, the map $k=k_{\mu,\la}$ fixes $d$. Its
target computes $L[d]$ correctly, by the absolute recursion on levels.
Consequently
\begin{equation}\label{lower}
               \theta_d=k((\mu^+)^{L[d]})\le b_\mu .
\end{equation}
The ordinals below $b_\mu$ are represented by functions
$\mu^r\to\mu^+$ on finitely many positions. Regard the function
and the second indices $j$ as part of a symbol, recording also which
positions share a first index. Use the increasing tuple of distinct
first indices as support. There are fewer than $\la$ symbols, since
$\Delta_\mu\le 2^{2^\mu}$ and there are at most $2^\mu$ functions
for each arity. The comparisons depend only on joint patterns by the
product definition. Lemma~\ref{patterns} bounds $b_\mu$ by $\rk T$.
Together with Proposition~\ref{compression} this proves both equalities.

For uniformity below $\chi$, code a copy of $(V_\chi,\in)$ on $\chi$
by $d_\chi$. Its collapse in $L[d_\chi]$ recovers the true $V_\chi$
and an enumeration. For each $\mu<\chi$ the actual measure list, the
function sets and all finite product tests are available there.
The quotient just described is therefore computed correctly and has
at most $\la$ representatives in that model. Thus $b_\mu<\theta_{d_\chi}$.
Given any bounded $d$, choose $\mu$ above its bound and then a higher
inaccessible $\chi<\la$. By \eqref{lower}, $\theta_d<\theta_{d_\chi}$.
This proves nonattainment and the strict inequality.
\end{proof}

\proofstart{B}
\begin{proof}[Proof of Theorem~\ref{B}]
A countable cofinal sequence of measurables suffices in
\eqref{lower}, so $\cof(\rho)=\omega$. The rank calculation and
Proposition~\ref{compression} give the strict inequality. In
$W_{\omega_1}$ the injection of $\rho$ into $\la$ given by
Lemma~\ref{ranks} has range of order type $\la$ in the natural order,
since $\rho\ge\la$. Transfer the ordering by ranks to $\la$ using
the increasing enumeration of this range.
\end{proof}

\subsection{An internal version of the rank bound}\label{internal}

The proof of \eqref{lower} used measures which may be absent from an
inner model $N$. A longer product makes it possible to leave the
measures out of the comparison rules altogether. This will isolate
what the ordinary Chang model can do.

\begin{prop}\label{internalbound}
Assume measurables are cofinal in $\la$ and $N$ contains every
bounded countable sequence in $\la$. Write
$\rho_N=\sup\{\theta_d:d\in N,\ d\subseteq\beta<\la\}$. Then
\[
 \rho_N=\sup\{r_{L[e]}:e\in N,\ e\subseteq\beta<\la\}
       \le r_N<\succN N .
\]
\end{prop}
\begin{proof}
By Lemma~\ref{patterns}, $r_{L[e]}<\theta_e$, and
$T^{L[e]}\subseteq T^N$ for $e\in N$. It suffices to realize each
$\theta_d$ as the type of an order on terms whose bounded comparison
code belongs to $N$.

Choose $\beta<\mu<\la$ with $d\subseteq\beta$ and $\mu$ measurable.
Take a limit $b>\la^+$ such that $L_b[d]$ contains bijections of
$\la$ with every ordinal in $[\la,\theta_d)$. Fix a regular
$\Omega>b$. Repeat one normal measure on $\mu$ for $\Omega$ steps,
obtaining $j:V\to Q$ and projections $c_\xi$ for $\xi<\Omega$.
By Lemma~\ref{product}, $c_\la=\la$.

Expand $L_b[d]$ by its canonical well-order, the predicate and constant
for $d$, its level map and the satisfaction relations for the earlier
levels. Use the image expansion on $L_{j(b)}[d]$. These expansions
are absolute, since the well-order is obtained by the first-definition
recursion and satisfaction concerns set structures. Use least-witness
Skolem functions, with a default. In this structure the $c_\xi$ are
order indiscernibles even with constants below $\beta$. Indeed a
formula on an increasing tuple is tested by the same repeated measure
quantifiers regardless of its positions, and the low constants are
fixed by $j$.

The hull of the projections and the low constants contains $\la$ and
its successor as computed by the level, namely $\theta_d$. Its
intersection with $\la$ has type $\la$. Its transitive collapse is
$L_{\bar b}[d]$ for $\bar b\ge\Omega$. To see this, intersect the hull
with each level whose index is in the hull. The intersection is
elementary in that level by relativization. At a successor the
definitions with parameters in the intersection give precisely the
members of the next intersection after collapse, by elementarity and
the satisfaction predicates. At a limit each member occurs at an
earlier indexed level in the hull. Induction and union give the claim,
and the $\Omega$ projections give the height bound. The collapse
therefore fixes both $\la$ and $\theta_d$, since the collapsed level
also computes the successor at $\la$ correctly. Thus the hull ordinals
below $\theta_d$ have order type $\theta_d$.

Write any term for such an ordinal using an increasing tuple before
$c_\la$, the middle point $c_\la$ and a tuple of $k$ later projections,
allowing dummy arguments. With the earlier tuple and middle point
fixed, the value does not depend on these last $k$ choices. Indeed the
comparison on two successive disjoint later tuples is constant by
indiscernibility. A strict comparison would produce $\Omega$ distinct
ordinals below $\theta_d$. Compare arbitrary tuples with a common
later one.

Make a symbol for each term with its low constants and numbers of
arguments. Its arity counts only the earlier places. The test for
admissibility is that the output be an ordinal below the successor
of the middle point in the structure. To compute this test or a pair
comparison, realize the joint earlier pattern among the first
$\omega$ projections, use $c_\omega$ as middle point and the next
finitely many projections for later places. Use initial segments of
the same later tuple for the two terms. Indiscernibility and the
independence just proved give exactly the desired order. The
projections through $\omega+\omega$ are bounded below $\la$ by
Lemma~\ref{product}. Their list belongs to $N$, and the image
structure is reconstructed there from $j(b)$ and $d$. Hence these
tests give a bounded code $e\in N$, using only finite syntactic
data and constants below $\mu$ as indices. Apply Lemma~\ref{patterns}.
\end{proof}

\section{Capturing an individual sequence}\label{one}

Fix a $<\la$-supercompact $\chi<\la$ under $\hyp$. For each
$p\subseteq\la$ in $L[c]$ with $\len(c)<\chi$ we shall find a
transitive model of $\ZFC$ containing $p$ whose successor at $\la$ is
at most $b_\kappa$ for some measurable $\kappa<\chi$. The model and
$\kappa$ may depend on $p$. Proposition~\ref{bmu} is what will make
the bound independent of both choices.

\subsection{Two reductions on ordinal parameters}

\begin{lem}\label{collapse}
If $c:\nu\to\Ord$, $\nu<\chi$, and $p\in L[c]\cap\Pow(\la)$, then
$p\in L[c']$ for some $c':\nu'\to\la$ with $\nu'<\chi$.
\end{lem}
\begin{proof}
Fix cardinals $\tau_n$ increasing to $\la$ and set $p_n=p\cap\tau_n$.
For each $n$ choose a level $L_{\alpha}[c]$ containing $p_n$.
Let $\zeta$ be the index of $p_n$ in that level's canonical well-order. We use the binary graph predicate on
ordinals, equivalently its paired code.

Take a regular $\Theta$ large enough that $H_\Theta$ contains $c$,
the level construction through $\alpha$, its canonical enumerations
and the satisfaction relations used in the recursion. Choose an
elementary substructure containing these objects and $p_n,\alpha,\zeta,
\nu,\tau_n$, including every ordinal below $\nu$ and $\tau_n$.
It has size $\max(\omega,|\nu|,\tau_n)<\la$. Its transitive collapse
fixes $p_n$ and takes $c$ to a sequence $c_n:\nu\to\la$, since all
ordinals in the collapse are below $\la$. If $\alpha_n,\zeta_n$
are the images of $\alpha,\zeta$, then $p_n$ is the element at
index $\zeta_n$ of $L_{\alpha_n}[c_n]$. Indeed the collapsed recursion
starts with the graph of $c_n$, takes definable subsets by absolute
set satisfaction, orders new definitions by their first descriptions,
and takes unions at limits. Induction gives the stated level and
well-order. There is no need for the collapse to fix the large
entries of $c$.

Record $\nu$, followed for each $n$ by
$\tau_n,\alpha_n,\zeta_n$ and the $\nu$ entries of $c_n$. This is a
list of length below $\chi$. Its constructible model recovers the
$p_n$ and takes their union.
\end{proof}

Call $\alpha\in[\chi,\la)$ a \emph{common fixed point} if
$h_\mu(\alpha)=\alpha$ for every measurable $\mu<\chi$. Every
inaccessible $\tau\in(\chi,\la)$ is such a point. For $\xi<\tau$
the product defining $h_\mu(\xi)$ has fewer than $\tau$ positions,
and counting functions gives $h_\mu(\xi)<\tau$. Use continuity at
$\tau$.

\begin{lem}\label{expressions}
For every $c':\nu'\to\la$ with $\nu'<\chi$ there exist $z\in V_\chi$
and a strictly increasing continuous sequence
$a=\seq{a_i:i<\eta}$ of common fixed points cofinal in $\la$,
with $\eta<\chi$, such that $c'$ belongs to every inner model of
$\ZFC$ containing $a$ and $z$.
\end{lem}
\begin{proof}
For each entry $\alpha$ construct an expression. Ordinals below
$\chi$ are constants and common fixed points are left as variables.
Otherwise choose $\mu<\chi$ with $h_\mu(\alpha)>\alpha$. Represent
$\alpha$ below $k_{\mu,\alpha}(\mu)$ by a function into $\mu$ with
finite support consisting of pairs $(\zeta,j)$ with $\zeta<\alpha$.
Extend to $\la$ repetitions. The same representative still denotes
$\alpha$, by the initial segment assertion of Lemma~\ref{product}.
This last step removes the need to know the length $\alpha$ in order
to evaluate the expression.

The only potentially large arguments now needed are the first
indices $\zeta$. For example, a support
$((\zeta,2),(\zeta,5),(\xi,1))$ with $\zeta<\xi$ produces two
arguments, with the repeated use of the first one recorded in the
instruction. Apply the same construction to those arguments.
The tree is finite, since it is finitely branching and ordinals
strictly decrease along a path. At each internal node store $\mu$,
$\mathcal U_\mu$, the function, the second indices and the full
ground sets of functions $\mu^r\to\mu$ for all finite $r$.
These data lie in $V_\chi$.

Add to the variable leaves a countable cofinal sequence of
inaccessibles above $\chi$, and close under limit points below $\la$.
Continuity preserves the fixed point property. Each added limit
is the supremum of an initial segment, so the resulting enumeration
$a$ still has length below $\chi$. Replace variable leaves by their
indices in $a$. The instructions for all the expressions form a
single $z\in V_\chi$ by regularity.

Given $a,z$, recover $\la=\sup\ran(a)$. Evaluate from the leaves
upwards by taking the position of each representative in the
quotient for $k_{\mu,\la}(\mu)$. The stored function sets ensure
the full quotient is used, and the finite measure tests and its
ordinal collapse are absolute.
\end{proof}

\subsection{Selecting the measures}

For normal measures $U,W$ on the same cardinal write $U\triangleleft W$
if $U\in\Ult(V,W)$, using the transitive ultrapower. A list is
Mitchell increasing when this relation holds for every ordered pair
of its entries in index order.

\begin{lem}\label{mitchell}
Given $\eta,\zeta<\chi$, some $\max(\eta,\zeta)<\kappa<\chi$ carries
a Mitchell increasing sequence of normal measures of length $\eta$.
\end{lem}
\begin{proof}
Choose a supercompactness ultrapower $j:V\to M$ at $\chi$ with
$V_{\chi+\omega}\subseteq M$. For this it suffices to take an
inaccessible target $\tau\in(\chi,\la)$, since $|V_{\chi+\omega}|<\tau$
and $M$ is closed under $\tau$-sequences. Derive the normal measure
$W$ at the seed $\chi$. Its ultrapower $Q$ factors into $M$ by
$k([f]_W)=j(f)(\chi)$. The factor fixes $\chi$ and smaller ordinals,
hence every subset of $\chi$ in $Q$. Both models have all subsets
of $\chi$, by taking intersections of images with $\chi$. Therefore
$k$ also fixes each measure on $\chi$ in $Q$.

The assertion that a normal measure $U$ on $\chi$ belongs to $Q$
can be checked in $M$. A representative may be taken to be a function
$f:\chi\to V_\chi$ which is almost everywhere a normal measure at
its argument. For such a function the representing equation says
\[
  X\in U\quad\Longleftrightarrow\quad
  \{v<\chi:X\cap v\in f(v)\}\in W\qquad (X\subseteq\chi).
\]
Indeed $v\mapsto X\cap v$ represents $X$ by normality, and the
ultrapower has all subsets of $\chi$. The witnesses and tests are
absolute by the rank inclusion.

Choose a function $g$ on $\chi$ assigning to each inaccessible
$\tau>\eta$ below $\chi$ a Mitchell increasing list on $\tau$,
stopping at length $\eta$ or as soon as no measure can be appended.
Use the empty list elsewhere. This is possible by recursion and choice.
Now $j(g)(\chi)=k([g]_W)$ has length at most $\eta$ and all its
entries belong to $Q$, by the fixing argument. In $M$ they are all
below $W$ in the Mitchell order. Since $W\in M$, a shorter list
could be extended, a contradiction. Reflect the witness $\chi<j(\chi)$
in $M$ back to $V$, keeping $\eta,\zeta$ fixed.
\end{proof}

We recall the precise genericity test we need. For a Mitchell
increasing list $\seq{U_i:i<\eta}$ on $\kappa$, with $\eta<\kappa$
a nonzero limit, fix representatives $f_i^j:\kappa\to V_\kappa$
of $U_i$ modulo $U_j$ for $i<j$. At position $j$ take the admissible
set $B_j\in U_j$ of inaccessibles $v>\eta$ where the earlier
$f_i^j(v)$ are normal measures on $v$ in the prescribed order and
\[
       [f_i^l\res v]_{f_l^j(v)}=f_i^j(v)\qquad(i<l<j).
\]
These tests hold at the normal seed of the $U_j$-ultrapower.
In particular the test for the last equation uses the original
$f_i^l$, recovered by restriction to $\kappa$ of its image. The
restriction to inaccessibles above $\eta$ is harmless.

For the Magidor forcing of \cite[Definition 2.1]{F} above $\eta$,
a condition specifies finitely many increasing point choices and a
large set at each remaining position. The measure for such a set is
determined by the next chosen point, or by the original measure if
there is no next point. Conditions with equal finite choices are
compatible by intersection. Thus the forcing has the $\kappa^+$-chain
condition.

We use the sufficient direction of \cite[Theorem 4.4]{F}. Over the
model of the list a strictly increasing $u\in\prod_{j<\eta} B_j$
is generic if the following tests hold for lists $X$ in that model.
\begin{enumerate}
\item For $X\in\prod_{i<\eta}U_i$, eventually $u(i)\in X(i)$ below
$\eta$.
\item At each nonzero limit $j<\eta$, for
$X\in\prod_{i<j}f_i^j(u(j))$, eventually $u(i)\in X(i)$ below $j$.
\end{enumerate}
For clarity, the displayed condition (2) in the author's version
of \cite[Theorem 4.4]{F} bounds the threshold by the length of the
whole list. At a nonzero limit $j$ we verify the stronger, local
form with a threshold strictly below $j$, as used in the proof of
that theorem. At successors there is no requirement. The criterion uses the given increasing list and
its coherent representatives. In particular its induction restricts
these data at a chosen point of Mitchell order at least the
required length \cite[Lemma 4.2]{F}. No maximality of the list
among measures on $\kappa$ is used. See also \cite[Observation 8.1]{F}
for the construction with an arbitrary increasing list of length
less than $\kappa$. The filter consists
of conditions agreeing with the listed points and admitting the
specified one-point extensions at all unfilled positions
\cite[Definition 4.3]{F}.

\begin{lem}[Genericity at selected stages]\label{selected}
For $a$ as in Lemma~\ref{expressions} and $\zeta<\chi$, there are
$\zeta<\kappa<\chi$ and a product $i:V\to Q$ of length $\la$ on
$\kappa$ such that $i(\kappa)=\la$ and $a$ is Magidor generic over
$Q$. Its extension inside $V$ satisfies
\[
 V_\kappa\subseteq Q[G],\qquad \succN{Q[G]}=i(\kappa^+)\le b_\kappa.
\]
\end{lem}
\begin{proof}
Choose $\kappa$ and $\seq{U_i:i<\eta}$ by Lemma~\ref{mitchell}.
To distinguish the map from a position index, denote the product
maps by $j_\alpha$, targets by $Q_\alpha$ and critical images by
$\gamma_\alpha$. Put $U_l$ at position $a_l$ and $U_0$ at every
other position. Take $i=j_\la$ and $Q=Q_\la$. At each selected stage
\[
                 a_l\le\gamma_{a_l}\le h_\kappa(a_l)=a_l
\]
by \eqref{sandwich}. Thus its projection is $a_l$ itself. This is
why common fixed points were needed before choosing $\kappa$.

Use in $Q$ the $i$-images of the list, representatives and admissible
sets. The indices are fixed. The seed test at position $a_l$ gives
$a_l\in i(B_l)$ since $B_l\in U_l$.

\step{The global test}
Every $X\in Q$ in the first test has a finite support. For each
$a_l$ beyond it, $X$ comes from $Q_{a_l}$ and the preimage of $X(l)$
belongs to $j_{a_l}(U_l)$ by elementarity. The normal seed belongs
to its image at the next step and is fixed thereafter. Thus
$a_l\in X(l)$ eventually, since $a$ is cofinal.

\step{The local test}
Let $j<\eta$ be a nonzero limit and $\beta=a_j$. At that step the
representing equations give
\begin{equation}\label{local}
               i(f_l^j)(\beta)=j_\beta(U_l)\quad(l<j).
\end{equation}
Immediately after the step this is the ultrapower computation by
$j_\beta(U_j)$, using $\gamma_\beta=\beta$. To pass to $Q$, the
factor from $Q_{\beta+1}$ fixes all ordinals below
$\gamma_{\beta+1}$, inaccessible in $Q_{\beta+1}$. It fixes the
entire rank below that cardinal and the ranks agree. Indeed at each
smaller rank apply the factor to a surjective enumeration of that
rank of length below the cardinal and use induction on the rank.
This proves \eqref{local}.

A local list $X$ is a sequence of length $j$ of subsets of $\beta$,
so is in that common rank. Hence $X\in Q_{\beta+1}\subseteq Q_\beta$,
the last inclusion holding because the step is an internal ultrapower.
By \eqref{local} its entries belong to $j_\beta(U_l)$ in $Q_\beta$.
Here $X$ has a finite support below $\beta$. Since
$\sup_{l<j}a_l=\beta$, the preceding seed argument applied to the
product ending at $\beta$ proves eventual membership \emph{below $j$}.

The criterion gives a filter $G$ recovered from $a$ in $V$, with
$a\in Q[G]$. The chain condition preserves the old successor of
$\la$ in $Q$, and $\la$ remains a cardinal since it is one in $V$.
The bound follows by \eqref{sandwich}. The product fixes $V_\kappa$
pointwise.
\end{proof}

\proofstart{A}
\begin{proof}[Proof of Theorem~\ref{A}]
Let $p$ code a well-order of $\la$ in $L[c]$ with $\len(c)<\chi$.
Apply Lemmas~\ref{collapse} and \ref{expressions}, then
Lemma~\ref{selected} with $\zeta$ above the rank of the instructions
$z$. The model $Q[G]$ contains $a,z$, hence $c'$ and $p$. Its order
type calculation is absolute. Varying the code gives
\[
 \theta_c\le\sup_{\mu<\chi\ {\rm measurable}} b_\mu
             \le\theta_{d_\chi}<\rho.
\]
Every bounded predicate is coded by its short characteristic
function. Since the choices of $\chi$ are cofinal in $\la$, the two
suprema are equal.
\end{proof}

\subsection{A cofinality predicate in the ordinary Chang model}

Theorem~\ref{A} concerns order types. The difference between the
actual subsets available from the two sources can already be seen
at countable length.

\begin{prop}\label{bit}
Under $\hyp$, if $p\subseteq\la$ belongs to $L[c]$ for a short
ordinal sequence $c$, then for each uncountable regular $\tau<\la$
there are arbitrarily high pairs $\alpha<\beta<\la$ of cofinalities
$\omega,\tau$ respectively such that
$\alpha\in p\longleftrightarrow\beta\in p$. In particular
$\{\alpha<\la:\cf(\alpha)=\omega\}$ belongs to $\Ch_\omega$ and to
no such $L[c]$.
\end{prop}
\begin{proof}
Capture $p$ in $Q[G]$ as in the preceding proof and choose a name
for it in $Q$ with finite support $F$. Fix a regular
$\upsilon\in(\max(\kappa,\tau),\la)$. Arbitrarily far up $\la$ there
is an interval $[\xi,\xi+\upsilon)$ disjoint from $F\cup\ran(a)$.
Indeed one can place $\upsilon$ disjoint such intervals in any tail,
and fewer than $\upsilon$ meet the forbidden set. On the chosen
interval the measure list is constant.

Relabel the indices by the identity outside the interval and on
its first $\omega$ points, sending $\xi+\omega+\gamma$ to
$\xi+\tau+\gamma$ for $\gamma<\upsilon$. This increasing injection
induces an elementary self-map of $Q$ fixing the range of $i$, the
name and all selected projections. It fixes the forcing, an image
under $i$, and maps $G$ into $G$ by the description of its conditions
above. Indeed it fixes each index below $\eta$ and every point
prescribed there. The self-map lifts by evaluation of image names
to an elementary map of $Q[G]$ fixing $p$, since every forcing
assertion witnessed by a condition of $G$ has its image witnessed
there too. It takes $\gamma_{\xi+\omega}$ to $\gamma_{\xi+\tau}$.
Their cofinalities follow from continuity and strict increase.
Finally $\Ch_\omega$ computes countable cofinality correctly by
closure.
\end{proof}

\section{The bounded part of a Chang model}\label{bounded}

We assume in this section only that inaccessibles are cofinal in $\la$.
There are two ways to assemble all the information at $\la$ present in
$\Ch_\nu$. One uses the bounded part of the model together with a single
$\nu$-sequence. The other takes direct limits of well-orders with
transition maps in that bounded part. The distinction between having
the maps separately and having their entire sequence is essential.

\begin{thm}\label{traces}
For $\omega\le\nu<\la$ one has
\begin{align*}
 \Ch_\nu\cap H_\la^V&=W_\nu\cap H_\la^V=B_\la,\\
 \Pow(\la)\cap\Ch_\nu
   &=\{p\subseteq\la:(\forall\beta<\la)\ p\cap\beta\in W_\nu\}\\
   &=\bigcup_{c\in{}^\nu\la}\bigl(\Pow(\la)\cap L(A_\nu,c)\bigr),\\
 \delta_\nu&=\sup_{c\in{}^\nu\la}\succN{L(A_\nu,c)} .
\end{align*}
Here $H_\la^V$ consists of sets of hereditary size below $\la$ and
$B_\la$ is the stage of Section~\ref{basics} for length $\nu$.
\end{thm}
\begin{proof}
\step{Collapsing a high stage}
For each inaccessible $\xi>\nu$ below $\la$, the stages before
$\xi$ have hereditary size below $\xi$, by regularity and the strong
limit property. Hence $B_\la\subseteq H_\la^V$. Conversely take
$x\in B_\alpha\cap H_\la^V$ for arbitrary $\alpha$. Choose $\xi$ as
above larger than $|\tc(\{x\})|$, and a regular $\Theta$ sufficiently
large to contain in $H_\Theta$ the stage recursion through $\alpha$
and all its satisfaction relations. Take $H\prec H_\Theta$ of size
$\xi$ containing these data, $\alpha,x,\nu$, and including all of
$\xi$ and $\tc(\{x\})$ pointwise. Arrange $ {}^\nu H\subseteq H$ by
adjoining all such sequences at each successor in a chain of
$\nu^+$ elementary hulls and taking its union. Here $\xi^\nu=\xi$,
and $\nu^+$ is regular.

Its transitive collapse fixes $x,\nu$ and is closed under external
$\nu$-sequences by lifting their entries. Thus the collapsed recursion
is correct through the image of $\alpha$, by the same stepwise
argument as in Lemma~\ref{hierarchy}. That image is below
$\xi^+<\la$. This proves $\Ch_\nu\cap H_\la^V=B_\la$.

\step{Computing the bounded stages from the set of sequences}
Work in $W_\nu$. For each such $\xi$ the full set $E={}^\nu\xi$
can be extracted from $A_\nu$. A constructible bijection of
$\nu\times\nu$ with $\nu$ identifies a $\nu$-sequence of elements
of $E$ with one member of $E$. Use also fixed partitions of $\nu$
to include finitely many ordinal tags below $\xi$ and a finite list
of such codes.

Recursively in $W_\nu$ compute the stages for $\alpha<\xi$ together
with partial surjections $E\rightharpoonup B_\alpha$. At stage zero
use an ordinal tag. At a limit record an earlier index and a code
there. At a successor one tag names the previous stage, a formula
number and finitely many old codes give a definable subset, and a
flattened list of old codes gives a sequence. Invalid codes are
ignored. For the transitive closure retain the old codes and include,
for each sequence $v$ and $i<\nu$, codes for $(i,v(i))$, $\{i\}$
and $\{i,v(i)\}$. The ordinals $i$ and their predecessors were
already present. This exhausts the descendants using Kuratowski
pairs. Every external sequence from the old stage occurs, since
in $V$ we may choose codes for its entries and flatten them into
one element of $E$. This proves correctness and surjectivity by
induction. No sequence of arbitrary choices of surjections is needed
in $W_\nu$. In particular $B_\la\subseteq W_\nu$, as desired.

\step{Reassembling the restrictions}
If $p\in\Ch_\nu\cap\Pow(\la)$, its bounded restrictions belong to
$B_\la$. Conversely, if all restrictions are in $W_\nu$, take
increasing cofinal cuts $\tau_n$ in $\la$. The countable list of
$p\cap\tau_n$ belongs to $\Ch_\nu$ by closure, hence so does $p$.
For each of these restrictions choose in $V$ a suitable $\xi$, a
stage index $\alpha<\xi$ and an $E$-code as above. These countably
many records and the cuts themselves can be flattened into one
$c:\nu\to\la$. The model $L(A_\nu,c)$ computes the same decoding
recursions and recovers $p$. Conversely all such models lie in
$\Ch_\nu$. Applying the resulting equality to well-order codes
proves the successor formula.
\end{proof}

In particular the ordinary Chang model has exactly the same bounded
predicates and the same bounded functions on the test domains
$[\omega_1]^r$ as $W_\omega$. Each of these objects has hereditary
size below $\la$. Under the measurable limit hypothesis,
Proposition~\ref{internalbound} now yields
\begin{equation}\label{ordinary}
 \rho_{\Ch_\omega}=\rho_{W_\omega}\le r_{W_\omega}
     =r_{\Ch_\omega}<\succN{W_\omega}\le\delta_\omega .
\end{equation}
The full tree uses functions on an uncountable domain. Closure under
countable sequences suffices for reassembling bounded restrictions,
but the argument for the full rank used all the test functions.

\begin{cor}[Direct limits]\label{limits}
The order types in $[\la,\delta_\nu)$ are exactly the well-ordered
direct limit types at least $\la$ of systems
\[
  \alpha_0\xrightarrow{e_0}\alpha_1\xrightarrow{e_1}
       \alpha_2\xrightarrow{e_2}\cdots
\]
where $\alpha_n<\la$ and the increasing injections $e_n$ belong
individually to $W_\nu$. Equivalently, the codes for the well-orders
in question can be taken from the closure of $\Pow(\la)\cap W_\nu$
in $ {}^\la 2$ for the topology of bounded initial segments.
\end{cor}
\begin{proof}
For a well-order in $\Ch_\nu$ take restrictions to initial squares at
cofinal cuts. Each restriction lies in $W_\nu$ by
Theorem~\ref{traces}, since it has hereditary size below $\la$.
Its ordinal collapse has type below $\la$. The maps induced by
inclusion between consecutive restrictions are in $W_\nu$ as well.
The direct limit recovers the order.

In the other direction the external countable list of maps is in
$\Ch_\nu$. Form the direct limit there, representing an element by
its first occurrence, a pair in $\omega\times\la$. The order collapses
to the true ordinal and the representatives inject into $\la$ there.
Finally, a code belongs to the stated closure exactly when all its
bounded restrictions are in $W_\nu$, by extending each restriction
by zeros. Apply Theorem~\ref{traces}. If the code is a well-order,
its approximants can themselves be well-order codes. Enlarge any
bounded segment of the code to a bounded square using ordinal pairing,
then append the remaining points in their natural order.
\end{proof}

\section{Capturing sequences by a product of blocks}\label{blocks}

To bound the successors in the Chang models we need an embedding
whose critical point is sent to $\la$ while its finite approximations
compute the relevant Chang model correctly. A single position at
each of $\omega$ stages with a measure on $\kappa$ would give too
few ordinals below the critical image. We allow a whole block of
coordinates at each stage. The argument that makes this useful is a
compression of the coordinates used by a given sequence to one
generator per block.

\begin{defn}\label{blockdef}
Write $\bound(\kappa)$ if $\kappa<\la$ is uncountable and there are
ultrapowers $j_n:V\to M_n$ by countably complete ultrafilters on
sets of size below $\la$ such that
\[
 \operatorname{crit}(j_n)=\kappa,\qquad
 \rho_n=j_n(\kappa),\qquad \sup_{n<\omega}\rho_n=\la.
\]
Write $\Pow_\kappa(\tau)=\{x\subseteq\tau:|x|<\kappa\}$. An
ultrafilter on it is fine if it contains $\{x:\alpha\in x\}$ for
each $\alpha<\tau$.
\end{defn}

The local hypothesis at $\kappa$ in Theorem~\ref{C} implies
$\bound(\kappa)$. For increasing cardinals $\tau_n>\kappa$ cofinal
in $\la$, use the indicated fine ultrafilters at those targets.
Completeness fixes the ordinals below $\kappa$. The class of the
identity function covers $j_n[\tau_n]$ and has internal size below
$j_n(\kappa)$, so $j_n(\kappa)>\tau_n$. The domains have size at
most $2^{\tau_n}<\la$. Counting functions into $\kappa^+$ shows
$j_n(\kappa^+)<\la$. This last estimate holds for every system in
Definition~\ref{blockdef}. Its critical point is measurable by
deriving a measure at the seed $\kappa$.

\begin{lem}\label{blockmap}
Given $\bound(\kappa)$ there is a product embedding $J:V\to M$
with finite initial products $J_m:V\to M^{(m)}$ such that
\[
 J(\kappa)=\la,\quad J(\kappa^+)<\la^+,\quad
 {}^\kappa M^{(m)}\subseteq M^{(m)} .
\]
The factor out of $M^{(m)}$ fixes all ordinals below $J_m(\kappa)$,
and $\sup_{m<\omega}J_m(\kappa)=\la$.
\end{lem}
\begin{proof}
\step{Measures on the coordinates of a block}
Each $M_n$ is closed under external $\kappa$-sequences. Given
representatives $f_l$ for $l<\kappa$, the class of
$u\mapsto\seq{f_l(u):l<\kappa}$ is a sequence of length
$j_n(\kappa)$ which can be restricted internally to $\kappa$,
since the smaller indices are fixed.

For a finite tuple $a$ of distinct ordinals below $\rho_n$ derive
the ultrafilter
\[
 E^n_a=\{X\subseteq\kappa^{\len(a)}:a\in j_n(X)\}.
\]
It is $\kappa$-complete. Deletions and permutations of coordinates
give the corresponding projections of measures. In a single block
every countable family $X_l\in E^n_{a_l}$ can be met by one assignment
of values below $\kappa$ to the union of the supports. To see this,
in $M_n$ assign $j_n(\xi)\mapsto\xi$ on the image of that countable
union. The assignment exists by closure and satisfies the image
requirements since $a_l\in j_n(X_l)$. The image of the countable
union is precisely the set of the images. Reflect existence back
to $V$.

\step{The product}
Use finite supports of pairs $(n,\xi)$ with $\xi<\rho_n$. Within a
block use $E^n_a$ on the tuple of indices used there, and between
blocks use the Fubini product with earlier blocks outside. As in
Lemma~\ref{product}, projection coherence gives independence of
unused coordinates. The formula induction and the set bound on
predecessors are unchanged. For well-foundedness take a putative
countable descent. In the first block ask that each of its comparisons
remain true on the later product. These are countably many large
requirements in that block, hence can be met simultaneously. Repeat
one block at a time. Every comparison uses finitely many blocks, so
the result is an actual descent. This gives the transitive target
$M$ and, by restricting to $n<m$, the finite targets $M^{(m)}$.

An old representative with values below $\kappa$ acquires no new
predecessors on adding blocks. At a good old input a smaller value
is constant almost everywhere on the new variables by
$\kappa$-completeness. This is the initial segment argument of
Lemma~\ref{product}. Each $J_m(\kappa)$ is below $\la$ by counting
supports and functions. Every predecessor of $J(\kappa)$ occurs
at a finite stage. In block $n$ the projections $b_{n,\xi}$ form a
strictly increasing list of length $\rho_n$ below $J(\kappa)$, by the
seed test. Together these facts give $J(\kappa)=\la$. There are at
most $\la$ finite supports and at most $2^\kappa$ functions into
$\kappa^+$ per support, so $J(\kappa^+)<\la^+$.

\step{One generator per block}
For a list of $\kappa$ elements of $M$ choose representatives.
In each block list all the coordinates used, padding to a function
$v_n:\kappa\to\rho_n$. Fix a surjection
$e:\kappa\to{}^{<\kappa}\kappa$ by inaccessibility. Since $v_n\in M_n$
and $\kappa<\rho_n$, some $\beta_n<\rho_n$ satisfies
$j_n(e)(\beta_n)=v_n$. The joint seed test gives
\begin{equation}\label{decoder}
       J(e)(b_{n,\beta_n})(l)=b_{n,v_n(l)}
                 \qquad(l<\kappa).
\end{equation}
This uses two coordinates, or one when they coincide.

The instructions specifying for each representative its finite list of
blocks and positions in $v_n$ have a code $z\subseteq V_\kappa$.
Such codes lie in $M$, since $J$ fixes $V_\kappa$ pointwise and
$z=J(z)\cap V_\kappa$. Here the fixing follows from completeness
of the finite products and inaccessibility of $\kappa$. The list
of images of the representing functions is the initial restriction
to $\kappa$ of the image of their list. Thus knowing
$\seq{b_{n,\beta_n}:n<\omega}$ suffices to evaluate every
representative in order, by \eqref{decoder}. For a finite initial
product the same proof requires only a finite tuple of projections,
already in that target. This proves the claimed closure.
\end{proof}

\subsection{The forcing for one list}

\begin{lem}\label{genericlist}
Every external $\kappa$-sequence of elements of $M$ belongs to some
set-generic extension $M[G]\subseteq V$ with
$\succN{M[G]}=J(\kappa^+)$. Consequently
$\delta_\nu\le J(\kappa^+)$ for $\omega\le\nu\le\kappa$.
\end{lem}
\begin{proof}
Use the $\beta_n$ chosen for the sequence in Lemma~\ref{blockmap},
and put $U_n=\{X\subseteq\kappa:\beta_n\in j_n(X)\}$. Principal
measures are allowed. In $M$ take the list $\seq{J(U_n):n<\omega}$,
the image of the ground list. A condition is a pair $(s,R)$, where
$R$ is a tree of finite sequences in $\la$ and the specified stem
$s\in R$ is comparable with every node of $R$. At each node of
length $n$ extending $s$, including $s$ itself, the immediate successor
set belongs to $J(U_n)$. A stronger condition $(t,S)$ must satisfy
$s\subseteq t$ and $S\subseteq R$. Specifying the stem separately
allows a string of principal measures. Equal stems give compatibility
by intersection, so the forcing has the $\la^+$-chain condition in $M$.

Write $w(n)=b_{n,\beta_n}$. We claim that for every assignment
$X$ in $M$ with $X(t)\in J(U_{\len(t)})$ for each finite $t$,
\begin{equation}\label{eventual}
            w(n)\in X(w\res n)\quad\text{for all sufficiently large }n.
\end{equation}
Indeed, beyond the finite block support of $X$, the argument
$w\res n$ and the representative of $X$ use only earlier blocks.
For almost all earlier inputs the value in question belongs to
$U_n$. The test on the last coordinate is exactly membership in
$U_n$, which proves \eqref{eventual}.

Here is why this gives genericity, including when some measures are
principal. In $M$ fix a dense open set $D$. Call a finite sequence
good if there is a tree with that stem such that every cone at some
fixed finite distance above the stem belongs to $D$, taking the
node of the cone as its specified stem. A large set
of good children makes the parent good. Choose witnessing trees,
use countable completeness of the ultrafilter to make the distance
constant on a large subset, and join the trees there. A bad stem would
therefore generate a condition all of whose nodes extending the stem
are bad. A stronger condition in $D$ would have a good stem, a
contradiction. Thus every stem is good.

Choose a witnessing tree for each stem in $M$. At $t$ intersect
the successor requirements from the trees for its initial segments
which still contain $t$, including its own tree. The intersection
is finite. By \eqref{eventual} the branch $w$ follows the whole
witnessing tree from a sufficiently late stem. It therefore meets
a cone in $D$. The trees followed by $w$ form a filter by taking
intersections above the longer of two stems. Their stems recover
$w$, since arbitrarily long stems are dense. Thus $M[G]$ contains
the required sequence by \eqref{decoder}. The chain condition
preserves the successor and $\la$ remains a cardinal in $M[G]$
because it is one externally.

Now take a well-order code $p\subseteq\la$ in $\Ch_\nu$.
By Lemmas~\ref{hierarchy} and \ref{blockmap}, $p$ belongs to each
finite target. For every $\xi<\la$ a sufficiently late factor to
$M$ fixes $p\cap\xi$, since it fixes $\xi$ and all smaller ordinals.
These restrictions thus belong to $M$. Capture a countable list
of them along cofinal cuts by the preceding argument, padding to
length $\kappa$. Its union is $p$. The type of each such code is
below $J(\kappa^+)$, although the filter may depend on the code.
This proves the assertion about $\delta_\nu$.
\end{proof}

\section{A second rank and the common upper bound}\label{second}

So far the bound $J(\kappa^+)$ depends on chosen ultrafilters.
Even a countable list of such choices may be missing from $L(V_\la)$.
We replace this bound by a tree defined for every inaccessible
$\kappa<\la$ whether or not $\bound(\kappa)$ holds. The only witnesses
in a node will be finitely many measures and lists of ordinals
ranking their comparisons.

\begin{defn}\label{blocktree}
A block consists of a finite arity $r$, a $\kappa$-complete ultrafilter
$U$ on $\kappa^r$ and a function
\[
        h:\{f:\kappa^r\to\kappa^+\}\longrightarrow\la
\]
such that $h(f)<h(g)$ exactly when $\{x:f(x)<g(x)\}\in U$,
and similarly for equality. An extension may append coordinates.
The new ultrafilter must project to the old one and the new $h$
must agree on functions pulled back by this projection.

The tree $S_\kappa$ consists of finite histories. At each step take
a finite initial segment of the $\omega$ blocks, extending the
previous segment and its individual blocks. Record also a function
$F$ from the product of the current tuple domains into $\kappa^+$.
After the first step require that $F$ be strictly below the pullback
of the preceding function in the Fubini product of the current
ultrafilters, with earlier blocks outside. The root is empty.
\end{defn}

It might seem enough to require completeness of each individual
ultrafilter. As the tuple domains grow, however, one must meet a
countable list of requirements on different domains simultaneously.
This is the purpose of the rank functions $h$.

\begin{lem}\label{thread}
Along an increasing $\omega$-sequence of blocks, one can assign
values consistently to all coordinates so as to meet one prescribed
measure-one requirement at each step.
\end{lem}
\begin{proof}
Intersect each requirement with the pullbacks of all earlier ones.
If no such assignment exists, the tree of tuples satisfying the
successive requirements, with the step number retained, is well
founded. It has at most $\kappa$ nodes, so all ranks are below
$\kappa^+$. At each step extend its tuple rank to a function $f_n$
on the full domain by assigning zero off the requirement. On the
next requirement $f_{n+1}$ is strictly below the pullback of $f_n$.
Thus $h_{n+1}(f_{n+1})<h_n(f_n)$ by coherence, a contradiction.
\end{proof}

\begin{prop}\label{twobounds}
For every inaccessible $\kappa<\la$, the tree $S_\kappa$ is well
founded and
\[
               \rk S_\kappa<\succN{W_{2^\kappa}}\le\delta_{2^\kappa}.
\]
If $\bound(\kappa)$ holds, every corresponding product of
Lemma~\ref{blockmap} satisfies
\[
                \delta_\kappa\le J(\kappa^+)\le\rk S_\kappa .
\]
\end{prop}
\begin{proof}
Suppose there were a branch. At the first block ask for each recorded
inequality involving it that the remaining product test hold. These
are countably many large requirements on the successive domains.
Pull back earlier requirements and intersect the finitely many
available by a given step. By Lemma~\ref{thread} one assignment meets
them all. Repeat for the next block with the preceding assignments
fixed. A block which stops growing is treated by repetitions. Every
inequality becomes an actual strict comparison after finitely many
blocks. The resulting infinite descent proves well-foundedness.

For the lower bound choose representatives for the ordinals below
$J(\kappa^+)$. Along a finite descending list retain all coordinates
encountered so far, appending new coordinates in each block, and
pull the current representative back to that domain. At the tuple
$a$ in block $n$ use $E^n_a$ with
\[
                         h(f)=j_n(f)(a).
\]
Its values are below $j_n(\kappa^+)<\la$. These assignments are
coherent under projections. With a fixed order of appending new
coordinates the construction respects initial segments. Thus the
descent tree of $J(\kappa^+)$ maps into $S_\kappa$ preserving the
root and extensions. The other lower inequality is
Lemma~\ref{genericlist}.

We check that the full tree is available in $W_\tau$ for
$\tau=2^\kappa$. Every $f:\kappa^r\to\kappa^+$ is bounded in
$\kappa^+$. The $h$-values on constant functions increase strictly
in a list of length $\kappa^+$. They are bounded in $\la$ because
$\cf(\la)=\omega<\kappa^+$, and hence the whole range of $h$ is
bounded. The domain of $h$ has size at most $\tau$, and the
ultrafilter and its transitive closure have size at most $\tau$.

For precision, every relation on a subset of $\tau$ can be coded
in $A_\tau$ by pairing. Thus $W_\tau$ contains all objects of
hereditary size at most $\tau$, by the collapse of well-founded
extensional diagrams. In particular it has the true function domain
of $h$ together with an enumeration of length at most $\tau$.
The list of values of $h$ in any such enumeration can be padded to
an element of $A_\tau$ by the boundedness just proved. This recovers
even those $h$ for which some values have cardinality above $\tau$.
The completeness tests, the functions $F$ and the remaining finite
tests all agree, using the true ordinal $\kappa^+$. This proves
agreement on the tree.

Group the histories by a strict bound $\xi<\la$ on the $h$-values.
Each group has external size below $\la$, since the domains have
size at most $\tau$ and at most $2^\tau$ measures are possible at
each finite arity. The bound $2^{\max(\tau,|\xi|)}$ suffices for
the entire group. Apply Lemma~\ref{ranks} in $W_\tau$.
\end{proof}

\proofstart{C}
\begin{proof}[Proof of Theorem~\ref{C}]
It suffices that $\bound(\kappa)$ hold cofinally often. Take a
strictly increasing cofinal sequence $\seq{\kappa_n:n<\omega}$
of such cardinals, with any associated products $J^n$. The Chang
models increase by padding. Proposition~\ref{twobounds} gives
\[
 \sigma=\sup_n J^n(\kappa_n^+)
        =\sup_{\kappa<\la\ {\rm inaccessible}}\rk S_\kappa
        =\sup_{\omega\le\nu<\la}\succN{W_\nu}.
\]
Indeed each $\delta_\nu$ is at most one of the first displayed
bounds, and each individual tree rank is strictly below a successor
in the last supremum. Also $\succN{W_\nu}\le\delta_\nu$.
For any $\nu$ choose $\kappa_n\ge\nu$. Then
$\delta_\nu<\delta_{2^{\kappa_n}}$, which gives nonattainment
and countable cofinality.

In $L(V_\la)$ the inaccessibles below $\la$ are computed correctly,
as are all the trees $S_\kappa$. Their finite histories have rank
below $\la$ by boundedness of each $h$, and all the local tests
agree. Thus the middle supremum is available there. For each
$\alpha<\sigma$ use the least inaccessible $\kappa<\la$ such that
$\alpha<\rk S_\kappa$. Pair this $\kappa$ with the value at $\alpha$
of the uniform injection from Lemma~\ref{ranks} for that tree.
This defines an injection of $\sigma$ into $\la$ in $L(V_\la)$.
The argument uses no choice of block systems in that model.
\end{proof}

A finer distinction is visible at the individual lengths. The local
fine measures in Theorem~\ref{C} put a strict upper bound on the
cofinality of each earlier successor.

\begin{cor}\label{cfbound}
If $\kappa$ satisfies the local fine ultrafilter hypothesis of
Theorem~\ref{C}, then
\[
 \nu<\cof(\delta_\nu)<\kappa\quad(\omega\le\nu<\kappa),
 \qquad
 \sup_{\omega\le\nu<\kappa}\delta_\nu<\delta_\kappa .
\]
\end{cor}
\begin{proof}
Lemma~\ref{hierarchy} gives the lower bound. Write
$r=\cof(\delta_\nu)$. By Lemma~\ref{genericlist},
$\delta_\nu<\la^+$, so regularity of $r$ and singularity of $\la$
give $r<\la$. If $r\ge\kappa$, project a sufficiently high fine
ultrafilter by intersection with $r$. Its ultrapower $j:V\to M$
has critical point $\kappa$ and is closed under $\kappa$-sequences.
Counting functions on the domain shows $j(\alpha)<\la$ for every
$\alpha<\la$, and continuity at $\la$ gives $j(\la)=\la$.
By Lemma~\ref{hierarchy} the Chang model for $\nu$ is unchanged,
so $j(\delta_\nu)=\delta_\nu$. The identity seed covers $j[r]$
and has internal size below $j(\kappa)\le j(r)$. Hence
$\gamma=\sup j[r]<j(r)$ by regularity in $M$. For a strictly
increasing cofinal $f:r\to\delta_\nu$, the value $j(f)(\gamma)$
bounds $j[f[r]]$ below $\delta_\nu$. This is impossible since
$j(\alpha)\ge\alpha$. Finally $\cof(\delta_\kappa)>\kappa$, so
each preceding successor is strictly smaller by the cofinality
bounds, and their supremum is smaller too.
\end{proof}

\section{The countable case}

The first rank gives a sharp comparison with the model closed under
$\omega_1$-sequences. At countable length we have two different
pieces of information. Proposition~\ref{bit} separates the actual
collections of subsets under $\hyp$. For the order types, already
at a limit of measurables,
\[
                     \cof(\rho)=\omega<\cof(\delta_\omega).
\]
This rules out equality but leaves the direction of comparison open
in our argument. By \eqref{ordinary}, a negative answer to the next
question requires a strict loss of rank in passing from $T$ to
$T^{\Ch_\omega}$.

\begin{ques}
Under $\hyp$, must $\rho<\delta_\omega$? Equivalently, is there
a well-order of $\la$ of type $\rho$ in the ordinary Chang model?
\end{ques}

For the second comparison the supremum is unchanged if all
$\Ch_\nu$ are replaced by $W_\nu$. For each separate length,
Theorem~\ref{traces} identifies the missing operation as adjoining
one possibly unbounded list to the bounded sequences.

\begin{ques}
Under $\hyp$, for which infinite $\nu<\la$ does
$\succN{W_\nu}=\delta_\nu$ hold? In particular, can taking the closure
of the well-order codes in the sense of Corollary~\ref{limits}
increase their supremum at $\nu=\omega$?
\end{ques}

\end{document}